\documentclass[11pt,a4paper]{article}
\usepackage[left=28mm,right=28mm,top=26mm,bottom=28mm,headheight=14pt,headsep=8.79mm,footskip=11.5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage{fancyhdr}
\definecolor{link}{HTML}{16645F}
\definecolor{navy}{HTML}{163B50}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Monotonicity of Relative Banzhaf Power in Bipartite Complete Games with Minimum},
 pdfauthor={Atsuhito Doi},pdfkeywords={voting power, Banzhaf index, complete games, semivalues, log-concavity}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Bz}{\mathrm{Bz}}
\newcommand{\Beta}{\operatorname{Beta}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{link}PREPRINT\quad /\quad 17 DECEMBER 2026\par}
\vspace{15pt}
\noindent{\LARGE\bfseries\color{navy}Monotonicity of Relative Banzhaf Power in\\[4pt]
Bipartite Complete Games with Minimum\par}
\vspace{6pt}
\noindent{\large\bfseries Atsuhito Doi}\quad{\small Independent Researcher}\par
\vspace{-1.75pt}\begin{abstract}
\vspace{-3pt}
\noindent A coalition wins exactly when it contains at least $a$ strong voters and at least $a+b$
voters in total. We prove the conjecture of Freixas and Kurz that a weak voter's
relative Banzhaf power strictly increases with $b$ and, for $b>0$, strictly
decreases with $a$. When voters share a random participation probability, the
comparison in $a$ holds for every law on $(0,1)$. Our sufficient conditions for
the comparison in $b$ cover all beta laws and all log-concave densities. An
equal mixture of two beta laws reverses this comparison in a five-voter game.

\smallskip
\noindent\emph{AI disclosure.} OpenAI's ChatGPT proposed the proofs, extensions and
examples, assisted with literature searches and numerical checks, and drafted the
English manuscript. The author selected the problem and examined the arguments
step by step.
\end{abstract}
\noindent\emph{Keywords:} voting power, Banzhaf index, complete simple games, semivalues.\\
\emph{JEL classification:} C71, D72.

\section{Introduction}\label{sec:main}
Partition the voters into $n_1$ strong voters (type~1) and $n_2$ weak voters
(type~2), where $n_1,n_2\ge1$ and $n=n_1+n_2$. A coalition containing $x$ strong
and $y$ weak voters wins precisely when
\begin{equation}\label{win}
 x\ge a\qquad\text{and}\qquad x+y\ge a+b,
 \qquad 1\le a\le n_1,\quad 0\le b<n_2 .
\end{equation}
For integer thresholds these are the bipartite complete games with minimum of Freixas and Kurz~\cite{FK},
with unique shift-minimal winning vector $(a,b)$. Increasing $a$ raises both
quotas, while increasing $b$ raises only the total quota. When exactly $a$
strong voters join, the coalition needs at least $b$ weak voters.

A swing for a voter is a losing coalition that wins when that voter joins.
If $c_i$ counts the swings for one fixed voter of type~$i$, the relative Banzhaf
index of that voter is $\Bz_i=c_i/(n_1c_1+n_2c_2)$. We keep the type sizes fixed
throughout and compare only admissible pairs.
\begin{theorem}[Freixas--Kurz conjecture]\label{main}
For the games in \eqref{win},
\[
\begin{alignedat}{2}
 \Bz_2(a,b) &> \Bz_2(a,b-1) &\qquad &\text{if } b\ge 1,\\
 \Bz_2(a,b) &< \Bz_2(a-1,b) &       &\text{if } b\ge 1 \text{ and } a\ge 2,\\
 \Bz_2(a,b) &= 0            &       &\text{if } b=0.
\end{alignedat}
\]
\end{theorem}
Freixas and Kurz proved the corresponding Shapley--Shubik ranking and
verified the Banzhaf ranking for $n\le100$ \cite[Corollary~4.2 and Remark~4.6]{FK}.
Theorem~\ref{main} proves both parts of their Conjecture~4.7. 
We pair a strong voter with a weak voter. Only coalitions
with exactly $a-1$ other strong voters contribute to the difference in their swing
counts. This pairing also works for size-dependent coalition weights.
\newpage
\section{A comparison of swing probabilities}\label{sec:pair}
Let $\mu$ be a probability law on $(0,1)$. Draw $p$ from $\mu$. Conditional on $p$,
each voter other than the voter under consideration joins independently with
probability $p$. Thus a \emph{particular} coalition of size $s$ has probability
\begin{equation}\label{weight}
 w_s=\int_{(0,1)}p^s(1-p)^{n-1-s}\dd\mu(p),\qquad 0\le s\le n-1 .
\end{equation}
Write $S_i$ for the probability of a swing for one voter of type~$i$. The scores $S_i$
are given by a semivalue in the probability-measure representation of Dubey, Neyman and
Weber~\cite{DNW}. See also Carreras, Freixas and Puente~\cite{CFP} on voting power. We normalize \emph{after} averaging,
so the individual power share is
\[
 P_i(a,b)=\frac{S_i}{n_1S_1+n_2S_2}.
\]
For $\mu=\delta_{1/2}$, $S_i=2^{1-n}c_i$ and $P_i=\Bz_i$. The uniform law gives
$w_s=s!(n-1-s)!/n!$, the Shapley--Shubik weights. For beta weights in data valuation, see Kwon and Zou~\cite{KZ}.

\subsection*{Pairing the two voters}
Fix a strong voter $u$ and a weak voter $v$. Let $W$ be the winning indicator
and abbreviate $T\cup\{u\}$ to $Tu$, with the same convention for $Tv$ and
$Tuv$. For each $T$ omitting both voters, put $s=|T|$. Its contribution to
$S_1-S_2$, after grouping coalitions by their intersection with the other
$n-2$ voters, is
\begin{align*}
 &w_s\bigl[(W(Tu)-W(T))-(W(Tv)-W(T))\bigr]\\
 &\quad +w_{s+1}\bigl[(W(Tuv)-W(Tv))-(W(Tuv)-W(Tu))\bigr]\\
 &=(w_s+w_{s+1})[W(Tu)-W(Tv)] .
\end{align*}
The two enlarged coalitions have the same size. Only the strong-voter quota
can distinguish them. The bracket equals one precisely when $T$ contains
$a-1$ strong voters and $k\ge b$ weak voters, and vanishes otherwise.

Put $m=n_2-1$ and $C_k=\binom{m}{k}$, taking binomial coefficients outside
their range to be zero. Since $s=a+k-1$ in the contributing terms,
\begin{equation}\label{gap}
 D:=S_1-S_2=\binom{n_1-1}{a-1}
 \sum_{k=b}^{m}C_k(w_{a+k-1}+w_{a+k})>0 .
\end{equation}
A weak voter can change only the total count. A swing therefore starts with
exactly $a+b-1$ voters, including $a+j$ strong voters for some $j\ge0$. Hence
\begin{equation}\label{weak}
 S_2=w_{a+b-1}\sum_{j=0}^{b-1}\binom{n_1}{a+j}C_{b-1-j}.
\end{equation}
The sum is empty for $b=0$ and has a positive first term for $b>0$.
Finally, writing $S_1=D+S_2$ gives
\begin{equation}\label{ratio}
 R=\frac{S_2}{D},\qquad P_2=\frac{R}{n_1+nR}.
\end{equation}
The last expression is strictly increasing in $R$. This reduces both power
comparisons to comparisons of a single ratio.
\newpage
\section{Comparing the thresholds}\label{sec:criteria}
For fixed $a$, define the positive sequence
\[
 F_k=C_k w_{a+k},\qquad 0\le k\le m .
\]
We will use either of the following two conditions on this sequence.
\begin{align}
 &F_{k+1}/F_k\text{ is nonincreasing in }k
     &&\text{(log-concavity)},\tag{A}\label{A}\\
 &F_k\text{ is nondecreasing in }k. &&\tag{B}\label{B}
\end{align}
\begin{theorem}\label{criterion}
For every law $\mu$ on $(0,1)$, $P_2(a,b)$ strictly decreases with $a$ for
$b>0$ and vanishes for $b=0$. For fixed $a$, if either \eqref{A} or \eqref{B}
holds, then $P_2(a,b)$ strictly increases with $b$.
\end{theorem}
\begin{proof}
By \eqref{gap}--\eqref{weak}, the step from $b=0$ to $b=1$, when available,
is strict. Suppose $b\ge1$ and put $t=b-1$. Divide $S_2$ and $D$ by
$\binom{n_1-1}{a-1}C_t w_{a+t}$. This gives $R=L(a,t)/V(a,t)$, where
\begin{align}
 L(a,t)&=\sum_{j=0}^t A_j(a)\frac{C_{t-j}}{C_t},
 & A_j(a)&=\frac{\binom{n_1}{a+j}}{\binom{n_1-1}{a-1}},\label{L}\\
 V(a,t)&=\sum_{k=t+1}^{m}\frac{C_k}{C_t}
 \frac{w_{a+k-1}+w_{a+k}}{w_{a+t}}. &&\label{V}
\end{align}
The sequence $q_s=w_{s+1}/w_s$ is nondecreasing. Indeed, the integrand
for $w_{s+1}$ in \eqref{weight} is the geometric mean of those for $w_s$
and $w_{s+2}$, so Cauchy--Schwarz gives $w_{s+1}^2\le w_s w_{s+2}$.

\smallskip\noindent\emph{Increasing $a$.}
For $a+j\le n_1$,
\[
 A_j(a)=\frac{n_1}{a}\prod_{\ell=1}^j\frac{n_1-a-\ell+1}{a+\ell}.
\]
Each $A_j$ is nonincreasing, including where it becomes zero, and $A_0=n_1/a$
strictly decreases. Thus $L$ strictly decreases. For $h=k-t\ge1$ the weight
quotient in \eqref{V} is
\[
 \frac{w_{a+k-1}+w_{a+k}}{w_{a+t}}
 =\left(\prod_{\ell=0}^{h-2}q_{a+t+\ell}\right)(1+q_{a+k-1}),
\]
with empty product one. Every factor is nondecreasing in $a$, so $V$ cannot
decrease. This proves the first comparison by \eqref{ratio}.

\smallskip\noindent\emph{Increasing $b$.}
The ratios $C_{k+1}/C_k=(m-k)/(k+1)$ decrease in $k$. Hence, for fixed $j$,
$C_{t-j}/C_t$ is nondecreasing in $t$ as a product of $j$ inverse ratios.
The additional summand in \eqref{L} is nonnegative, so $L$ cannot decrease.
Now write
\begin{equation}\label{tail}
 V(a,t)=\sum_{i=1}^{m-t} H_{t+i}\frac{F_{t+i}}{F_t},
 \qquad H_k=1+\frac{1}{q_{a+k-1}} .
\end{equation}
Under \eqref{A}, $F_{t+i}/F_t$ is a product of $i$ nonincreasing successive
ratios. Since $H_k$ is nonincreasing, each remaining term in \eqref{tail}
cannot increase as $t$ increases by one, and the last positive term drops out.
Under \eqref{B}, the numerator $\sum_{k=t+1}^{m}H_kF_k$ strictly decreases
while the denominator $F_t$ cannot decrease. Either way $V$ strictly decreases.
Since $L>0$, \eqref{ratio} gives the result.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{main}]
For a fixed $p\in(0,1)$, take $\mu=\delta_p$. Then
\[
 \frac{F_{k+1}}{F_k}=\frac{m-k}{k+1}\frac{p}{1-p}
 \qquad(0\le k<m),
\]
which decreases in $k$. Thus \eqref{A} holds for every $a$. Apply
Theorem~\ref{criterion} with $p=1/2$.
\end{proof}
\begin{corollary}[Ranking of comparable games]\label{rank}
Suppose that for each $a$ at least one of \eqref{A} and \eqref{B} holds.
For distinct pairs satisfying $a\ge a'$ and $b\le b'$,
\[
 P_2(a,b)\le P_2(a',b'),\qquad P_1(a,b)\ge P_1(a',b'),
\]
with equality exactly when $b=b'=0$. For $1\le b<n_2$,
\[
 0=P_2(a,0)<P_2(n_1,1)\le P_2(a,b)\le P_2(1,n_2-1)<1/n .
\]
\end{corollary}
\begin{proof}
Apply the one-step comparisons successively and use $n_1P_1+n_2P_2=1$.
The upper bound follows from $S_1>S_2$ in \eqref{gap}.
\end{proof}
For relative Banzhaf power this proves the ranking in \cite[Corollary~4.8]{FK}.
When $n_2=1$, the only admissible value is $b=0$.

\section{Conditions on the mixing density}\label{sec:density}
A density test avoids checking a new sequence for every pair of type sizes.
Throughout, a function is log-concave if its positive set is an interval and
its logarithm is concave there. Conditions on densities refer to a choice of
representative.
\begin{theorem}\label{density}
Suppose $\mu$ has a density $f$ on $(0,1)$ satisfying both conditions below.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item $p(1-p)f(p)$ is log-concave.
\item $pf(p)$ is log-concave or nondecreasing.
\end{enumerate}
For all type sizes, Theorem~\ref{main} holds with $P_2$ in place of $\Bz_2$,
and Corollary~\ref{rank} applies.
\end{theorem}
To see why these two functions appear, set $g(p)=p^a(1-p)^{n_1-a}f(p)$.
Since $n-1=n_1+m$, the sequence in Section~\ref{sec:criteria} becomes
\begin{equation}\label{transform}
 F_k=\int_0^1 B_k(p)g(p)\dd p,
 \qquad B_k(p)=\binom mk p^k(1-p)^{m-k}.
\end{equation}
\begin{lemma}\label{preserve}
Let $g$ be nonnegative and integrable on $(0,1)$ with positive integral.
If $g$ is log-concave, the sequence in \eqref{transform} satisfies \eqref{A}.
If $g$ is nondecreasing, it satisfies \eqref{B}.
\end{lemma}
\begin{proof}[Proof of Theorem~\ref{density} assuming Lemma~\ref{preserve}]
For $a<n_1$, factor
\[
 g(p)=p^{a-1}(1-p)^{n_1-a-1}\bigl[p(1-p)f(p)\bigr].
\]
The exponents are nonnegative, so all three factors are log-concave.
For $a=n_1$, write $g(p)=p^{a-1}[pf(p)]$. The first factor is both log-concave
and nondecreasing, so the product inherits whichever property holds for the
second factor. Apply Lemma~\ref{preserve} and Theorem~\ref{criterion}.
\end{proof}
\newpage
\subsection*{Preservation of monotonicity and log-concavity}
\begin{proof}[Proof of Lemma~\ref{preserve}]
First suppose $g$ is nondecreasing. The beta integral gives
$\int_0^1 B_j(p)\dd p=1/(m+1)$ for every $j$. Since
$B_{j+1}/B_j=\frac{m-j}{j+1}\frac{p}{1-p}$, the difference $B_{j+1}-B_j$
changes sign from negative to positive at $c=(j+1)/(m+1)$. Thus
\[
 F_{j+1}-F_j=\int_0^1(B_{j+1}(p)-B_j(p))(g(p)-g(c))\dd p\ge0 .
\]

Now suppose $g$ is log-concave. Fix $0\le k\le m-2$ and put
\[
 r=\frac{F_{k+1}}{F_k},\qquad A(p)=r(1-p)+p,\qquad
 h(p)=A(p)^{m+2}g(p).
\]
We want to deduce $F_{k+2}-rF_{k+1}\le0$ from $F_{k+1}-rF_k=0$.
Since $A$ is positive and affine, $h$ is log-concave.
It is bounded and unimodal. Indeed, an affine upper support to $\log h$ at
an interior point of its positive set bounds $\log h$ from above on that set.
Thus $h$ has bounded variation. Take its right-continuous version on $(0,1)$
and extend it by one-sided limits at the endpoints. For some $c\in[0,1]$, the
signed measure $\mathrm dh$ is nonnegative on $(0,c)$ and nonpositive on $(c,1)$.

For $0\le j<m$ define
\[
 K_j(p)=\frac{p^{j+1}(1-p)^{m-j}}{A(p)^{m+1}},
 \qquad d_j=\frac{m!}{(j+1)!(m-j)!}.
\]
The choice of $A$ gives $(p/A)'=r/A^2$ and $((1-p)/A)'=-1/A^2$.
Differentiating $K_j=(p/A)^{j+1}((1-p)/A)^{m-j}$ yields
\[
 d_j K_j'(p) A(p)^{m+2}=r B_j(p)-B_{j+1}(p).
\]
Both endpoint values of $K_j$ vanish. Lebesgue--Stieltjes integration by parts gives
\begin{equation}\label{ibp}
 F_{j+1}-rF_j
 =-d_j\int_0^1 K_j'(p)h(p)\dd p
 =d_j\int_{(0,1)}K_j(p)\dd h(p).
\end{equation}
For $j=k$ the last integral vanishes. If $0<c<1$, then
\[
 \int_{(0,1)}K_{k+1}\dd h
 =\int_{(0,1)}
 \left(\frac{p}{1-p}-\frac{c}{1-c}\right)K_k(p)\dd h(p)\le0.
\]
Indeed, the factor in parentheses has the opposite sign to $\mathrm dh$
on either side of $c$ and vanishes at $c$. If $c=0$ or $1$, the measure has
one sign, so $\int K_k\dd h=0$ and $K_k>0$ on $(0,1)$ imply $\mathrm dh=0$
there. Applying \eqref{ibp} at $j=k+1$ now gives $F_{k+2}\le rF_{k+1}$.
\end{proof}
\noindent\textit{Relation to normalized moments.}
The log-concavity assertion also follows from the normalized moment inequality
of Fradelizi, Gu\'edon and Pajor~\cite{FGP} in the form stated in
\cite[Proposition~3.2]{FLM}. Set $M=m+2$ and $\phi(x)=(1+x)^{-M}g(x/(1+x))$ for $x>0$, with $\phi(0)=0$.
On $\{\phi>0\}$, the function $\phi^{-1/M}$ is convex, since it is
the perspective of the convex function $g^{-1/M}$ evaluated at $(x,1+x)$.
Thus $\phi$ is $(-1/M)$-concave. The cited inequality gives log-concavity in
$u\in(0,M)$ of the normalized moment
\[
 \frac{\int_0^\infty x^{u-1}\phi(x)\dd x}{\mathrm B(u,M-u)} .
\]
At $u=k+1$, the substitution $x=p/(1-p)$ gives $(m+1)F_k$. Here $\mathrm B$ is the beta function.
\newpage
\section{Examples and the effect of mixing}
\linespread{1}\selectfont
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
\setlength{\topsep}{4pt}
\begin{corollary}[Examples of mixing laws]\label{examples}
Theorem~\ref{main} holds with $P_2$ in place of $\Bz_2$ for each law below.
In the first four rows,
$I=(\ell,u)$ with $0\le\ell<u\le1$.
\end{corollary}
\par\smallskip
\begingroup\centering
\small
\renewcommand{\arraystretch}{1.02}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Law & Density up to a constant & Parameters\\
\midrule
Uniform on $I$ & $1$ & \textemdash\\
Truncated normal on $I$ & $\exp[-(p-\eta)^2/(2\sigma^2)]$ & $\eta\in\mathbb R,\ \sigma>0$\\
Truncated exponential on $I$ & $e^{-\rho p}$ & $\rho>0$\\
Triangular on $I$ & $\min\{\frac{p-\ell}{c-\ell},\frac{u-p}{u-c}\}$ & $\ell<c<u$\\
Beta on $(0,1)$ & $p^{\alpha-1}(1-p)^{\beta-1}$ & $\alpha,\beta>0$\\
Exponentially tilted beta on $(0,1)$ & $p^{\alpha-1}(1-p)^{\beta-1}e^{\lambda p}$ & $\alpha,\beta>0,\ \lambda\ge0$\\
\bottomrule
\end{tabular*}
\par\endgroup\smallskip
\begin{proof}
The first four densities are log-concave, even after extension by zero, so
Theorem~\ref{density} applies. In the last two rows, $p(1-p)f(p)$ is log-concave,
while $pf(p)$ is log-concave for $\beta\ge1$ and increasing for $0<\beta<1$.
\end{proof}
\noindent\textit{The ten-voter comparison.}
With seven strong and three weak voters, moving from $(7,1)$ to $(1,2)$
lowers $a$ and raises $b$. Both changes favor weak voters under
Corollary~\ref{rank}. Freixas and Kurz~\cite[Remark~4.10]{FK} show that general
semivalue weights can reverse this ranking.

Under \eqref{weight}, this reversal is impossible. A weak voter's share
$P_2=1/(7T+3)$ decreases as the ratio $T=S_1/S_2$ rises. By
\eqref{gap}--\eqref{weak}, $T(7,1)=3+3q_7+q_7q_8$ and $T(1,2)=(36+q_2)/35$.
A common random participation probability makes the ratios $q_s=w_{s+1}/w_s$
nondecreasing (see the proof of Theorem~\ref{criterion}). In particular, $q_2\le q_7$, so
\[
 35[T(7,1)-T(1,2)]=69+105q_7+35q_7q_8-q_2>0 .
\]
Thus every mixing law on $(0,1)$ gives a weak voter more power in $(1,2)$
than in $(7,1)$. Can a weak voter nevertheless lose power when only $b$ increases?

\smallskip\noindent\textit{A reversal with five voters.}
Fix $n_1=a=1$ and $n_2=4$. Raising $b$ from one to two now requires a
second weak voter to join the strong voter. For $b\ge1$,
$S_1=\sum_{k=b}^4\binom4k w_k$ and $S_2=\binom3{b-1}w_b$.
Each row mixes the two laws equally. For $\mu=\Beta(\alpha,\beta)$,
$w_s=\mathrm B(s+\alpha,4-s+\beta)/\mathrm B(\alpha,\beta)$.
\par\smallskip
\begingroup\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Components & $d$ & $d(w_0,w_1,w_2,w_3,w_4)$ & $P_2(1,1)$ & $P_2(1,2)$\\
\midrule
$\delta_{1/10},\ \delta_{9/10}$ & $10000$ & $(3281,369,81,369,3281)$ & $369/8195$ & $243/6215$\\
$\Beta(1,12),\ \Beta(12,1)$ & $1820$ & $(683,47,13,47,683)$ & $47/1325$ & $3/85$\\
\bottomrule
\end{tabular}
\par\endgroup\smallskip
In both rows, $S_2$ falls by a larger percentage than $S_1$, so $P_2(1,2)<P_2(1,1)$.
Each beta law alone gives the opposite ranking by Corollary~\ref{examples}, yet
their smooth mixture with density $6[(1-p)^{11}+p^{11}]$ reverses it.

\begingroup
\hypersetup{urlcolor=black}
\linespread{1}
\endgroup
\end{document}